\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb{R}}
\DeclareMathOperator{\vol}{vol}
\setlist{itemsep=2pt,topsep=4pt}
\newcommand{\pr}[1]{\href{https://github.com/lefttosolve2/open-math-agents/pull/#1}{\##1}}

\title{A homogeneous mono-monostatic polyhedron with 245 edges}
\author{Junhui Choi\thanks{Independent researcher. The polyhedron, the proofs, the programs and the text were produced by the AI system Claude Opus 5.6 (Anthropic); see Section~\ref{sec:ai} for who did what. The data, the programs and the Lean project are available at \href{https://doi.org/10.5281/zenodo.25564130}{doi:10.5281/zenodo.25564130}.}}
\date{23 December 2026 \quad (version 1, not peer reviewed)}

\hypersetup{pdfauthor={Junhui Choi},pdftitle={A homogeneous mono-monostatic polyhedron with 245 edges}}

\begin{document}
\maketitle

\begin{abstract}
\noindent
A convex solid of uniform density is called mono-monostatic if it has exactly one stable and exactly one unstable equilibrium on a horizontal plane. The paper gives a mono-monostatic convex polyhedron with $128$ faces, $245$ edges and $119$ vertices. Its vertices have rational coordinates, and it has no other equilibrium. The smallest number of edges of such a polyhedron that we found in public sources on 23 December 2026 was $259$ (Cameron-Lyons, not peer reviewed). In the terminology of Domokos, Kov\'acs, L\'angi, Reg\H{o}s and Varga, the example shows that the mechanical complexity $C(1,1)$ is at most $490$. The statement is proved in the proof assistant Lean~4, with the centre of mass defined as an integral, and two separately written programs confirm the numbers in exact arithmetic. The polyhedron was found by a computer search that started from polyhedra published by other authors. It is not claimed that $245$ is the smallest possible number. The polyhedron, the proofs, the programs and the text were produced by an AI system, Claude Opus 5.6, in a project initiated by the author, who has no mathematical training beyond school level and has not checked the mathematics. The result has not been peer reviewed.
\end{abstract}

\section{Introduction}

Consider a convex solid of uniform density on a horizontal plane. It can rest in balance on a boundary point $q$ if the plane through $q$ perpendicular to the segment from the centre of mass $G$ to $q$ supports the solid. Such points $q$ are called equilibria. They are stable, of saddle type or unstable; the definitions are given in Section~\ref{sec:def}. A solid with exactly one stable and exactly one unstable equilibrium is called \emph{mono-monostatic}. V\'arkonyi and Domokos showed that such solids exist and thereby answered a question of Arnold~\cite{VD1,VD2}.

That there are convex polyhedra with this property was proved by L\'angi~\cite{Langi}. The proof approximates a smooth body and gives no explicit polyhedron. In September 2026 Schettini Gherardini~\cite{SG} published two explicit polyhedra; according to that paper no explicit example had been published before, as far as its author was aware. The smaller one has $56\,946$ faces and $170\,832$ edges. Since then much smaller examples have been published, most of them in pull requests to the public repository~\cite{LTS}, which asks for the least number of faces. The present paper concerns the number of edges.

\begin{theorem}\label{thm:main}
There is a convex polyhedron with $128$ faces, $245$ edges and $119$ vertices, all with rational coordinates, that as a solid of uniform density has exactly one stable equilibrium, exactly one unstable equilibrium and no other equilibrium. Both equilibria are nondegenerate.
\end{theorem}

The polyhedron is given explicitly in the archive~\cite{data}. The theorem does not say that $245$ is the smallest possible number of edges.

Domokos, Kov\'acs, L\'angi, Reg\H{o}s and Varga~\cite{BP} define the mechanical complexity of a polyhedron as the total number of its faces, edges and vertices minus the number of its equilibria. By Euler's formula and the relation $S-H+U=2$ for the numbers of stable, saddle-type and unstable equilibria, the mechanical complexity of a mono-monostatic polyhedron is twice the number of its edges. Let $C(1,1)$ be the infimum of the mechanical complexity of the mono-monostatic polyhedra. Theorem~\ref{thm:main} shows that $C(1,1)\le490$. The paper~\cite{BP} offers a prize for establishing the value of $C(1,1)$, which an upper bound does not do.

\paragraph{Earlier examples.} Table~\ref{tab:records} lists the explicit examples with few edges that we found in public sources (GitHub, Zenodo, arXiv, Hexagon and web searches, last on 23 December 2026).

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrll@{}}
\toprule
edges & faces & vertices & source & date (2026) \\ \midrule
$170\,832$ & $56\,946$ & $113\,888$ & Schettini Gherardini~\cite{SG} & 7 September \\
$278$ & $128$ & $152$ & taylorbereiter~\cite{TB} & 1 December \\
$274$ & $112$ & $164$ & rongou~\cite{PR296967} & 15 December \\
$261$ & $118$ & $145$ & hmyuuu~\cite{PC} & 19 December \\
$259$ & $118$, $119$ & $143$, $142$ & Cameron-Lyons~\cite{PR329611} & 20 December \\
$245$ & $128$ & $119$ & this paper & \\ \bottomrule
\end{tabular}
\caption{Explicit mono-monostatic polyhedra of uniform density. For pull requests and issues the date is the day on which they were opened. The first entry is a preprint, and the next four are contributions to public repositories; to our knowledge none of them has been peer reviewed. We counted the examples with $278$ and $259$ edges again and confirmed the numbers. The other numbers are those given by the authors.}
\label{tab:records}
\end{table}

The polyhedron of Theorem~\ref{thm:main} does not improve the number of faces, which is the quantity asked for in~\cite{LTS}: it has $128$ faces, and the pull request~\cite{PR333779} gives an example with $111$. Its number of vertices, $119$, is smaller than that of the examples in Table~\ref{tab:records} and that of an example with $137$ vertices in~\cite{PR329611}. We did not search separately for examples with few vertices.

Two items need a comment. The polyhedron Arc100 in~\cite[Theorem~1.4]{Arc100} has only $239$ edges. However, its equilibria are counted with respect to a chosen interior point that is not its centre of mass. With respect to the exact centre of mass we count $16$ stable, $36$ saddle-type and $22$ unstable equilibria, so it is not an example of the kind considered here. The repository~\cite{TB} contains a file with the name \texttt{E246-bend-near-miss.json}. As the name says, this polyhedron with $246$ edges is not an example either; we count one stable, one saddle-type and two unstable equilibria. The same repository states that every example has at least $17$ edges. We did not check this lower bound.

\section{Definitions}\label{sec:def}

Let $P\subset\R^3$ be a convex polyhedron with interior points, and let
\[
G=\frac1{\vol(P)}\int_P x\,dx
\]
be its centre of mass for uniform density. It is an interior point of $P$. We use the definitions of~\cite[Definition~1]{BP}. A boundary point $q$ of $P$ is an \emph{equilibrium} if
\begin{equation}\label{eq:eq}
\langle x-q,\,q-G\rangle\le0\qquad\text{for all }x\in P,
\end{equation}
that is, if the plane $E_q$ through $q$ perpendicular to $q-G$ supports $P$. The set $P\cap E_q$ is a face, an edge or a vertex of $P$. The equilibrium is \emph{nondegenerate} if $q$ lies in the relative interior of this set. It is then called \emph{stable}, \emph{of saddle type} or \emph{unstable} if $P\cap E_q$ is a face, an edge or a vertex, respectively. A face is a maximal flat piece of the boundary, so coplanar pieces are counted once.

If the vertices, edges and faces of $P$ are known, the equilibria can be found with finitely many comparisons:
\begin{itemize}
\item a face contains a stable equilibrium if and only if the foot of the perpendicular from $G$ to its plane lies in the relative interior of the face;
\item an edge contains an equilibrium of saddle type if and only if the foot $p$ of the perpendicular from $G$ to its line lies strictly between its endpoints and $\langle w-p,\,p-G\rangle<0$ for every vertex $w$ that is not on the edge;
\item a vertex $v$ is an unstable equilibrium if and only if $\langle w-v,\,v-G\rangle<0$ for every other vertex $w$.
\end{itemize}
If none of the numbers whose signs are used is zero, there are no degenerate equilibria.

\section{The polyhedron}\label{sec:poly}

The file \texttt{E245\_F128\_V119.json} of the archive~\cite{data} contains four integers $X,Y,Z,W$ for each vertex; the vertex is the point $(X/W,\,Y/W,\,Z/W)$. The SHA-256 value of this file is
\begin{center}
\texttt{dba0ed0ae1551e1af40571761c8d1200df014aa72812543fb032d2bd35466a7f}.
\end{center}
Many faces have more than three vertices, and many vertices lie on more than three faces, so the coordinates cannot be rounded independently of each other. For this reason the integers are long; the longest one has $286$ digits. Table~\ref{tab:types} shows the numbers of faces and vertices of each kind.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
vertices of the face & 3 & 4 & 5 & 6 & 7 & 9 & 10 & 13 & 25 \\
number of faces & 84 & 25 & 11 & 2 & 2 & 1 & 1 & 1 & 1 \\ \midrule
edges at the vertex & 3 & 4 & 5 & 6 & 7 & 15 & 17 & 18 & \\
number of vertices & 57 & 37 & 15 & 3 & 4 & 1 & 1 & 1 & \\ \bottomrule
\end{tabular}
\caption{The $128$ faces by their numbers of vertices and the $119$ vertices by their numbers of edges.}
\label{tab:types}
\end{table}

The polyhedron is shown in Figure~\ref{fig:views}. The stable equilibrium lies on the face with $25$ vertices. The unstable equilibrium is the vertex $q$ that is farthest from $G$. It is also a vertex of the face with $25$ vertices, and $17$ edges meet there. If the distance from $G$ to $q$ is taken as the unit of length, the distance from $G$ to the plane of the resting face is $0.314$, the distance from $G$ to the nearest of the other face planes is $0.393$, and the diameter of the polyhedron is $1.546$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[line join=round,line cap=round,line width=0.12mm]
\begin{scope}[shift={(2.535,1.430)}]
\filldraw[fill=black!6] (-0.778,1.421)--(-0.602,-1.413)--(-0.554,1.419)--cycle;
\filldraw[fill=black!6] (-1.760,-1.417)--(-1.210,1.454)--(-1.470,1.493)--cycle;
\filldraw[fill=black!12] (-2.436,-1.396)--(-2.385,-1.413)--(-2.337,-1.418)--(-1.706,1.493)--(-1.966,1.582)--cycle;
\filldraw[fill=black!9] (-0.554,1.419)--(-0.338,1.391)--(-0.165,1.386)--(0.179,2.401)--cycle;
\filldraw[fill=black!7] (-0.602,-1.413)--(-0.409,-1.430)--(-0.203,-1.430)--(-0.338,1.391)--cycle;
\filldraw[fill=black!5] (-1.247,-1.418)--(-0.778,1.421)--(-0.998,1.455)--cycle;
\filldraw[fill=black!9] (-1.470,1.493)--(-1.210,1.454)--(-0.998,1.455)--(0.179,2.401)--cycle;
\filldraw[fill=black!8] (-0.998,1.455)--(-0.778,1.421)--(-0.554,1.419)--(0.179,2.401)--cycle;
\filldraw[fill=black!6] (-0.966,-1.430)--(-0.785,-1.430)--(-0.602,-1.413)--(-0.778,1.421)--cycle;
\filldraw[fill=black!18] (-2.535,-1.325)--(-2.527,-1.371)--(-2.518,-1.398)--(-2.492,-1.430)--(-2.475,-1.430)--(-2.457,-1.419)--(-2.436,-1.396)--(-1.966,1.582)--(-2.420,-0.007)--(-2.448,-0.187)--(-2.474,-0.367)--(-2.495,-0.531)--(-2.516,-0.722)--cycle;
\filldraw[fill=black!31] (-0.785,-1.430)--(-0.409,-1.430)--(-0.602,-1.413)--cycle;
\filldraw[fill=black!8] (-0.165,1.386)--(-0.100,-1.430)--(0.190,-1.430)--cycle;
\filldraw[fill=black!31] (-2.518,-1.398)--(-2.500,-1.430)--(-2.492,-1.430)--cycle;
\filldraw[fill=black!5] (-1.392,-1.419)--(-1.247,-1.418)--(-0.998,1.455)--(-1.210,1.454)--cycle;
\filldraw[fill=black!6] (-0.602,-1.413)--(-0.338,1.391)--(-0.554,1.419)--cycle;
\filldraw[fill=black!5] (-1.247,-1.418)--(-1.100,-1.430)--(-0.966,-1.430)--(-0.778,1.421)--cycle;
\filldraw[fill=black!11] (-2.337,-1.418)--(-2.273,-1.430)--(-2.205,-1.430)--(-2.123,-1.416)--(-1.706,1.493)--cycle;
\filldraw[fill=black!9] (-2.123,-1.416)--(-2.070,-1.419)--(-1.470,1.493)--(-1.706,1.493)--cycle;
\filldraw[fill=black!8] (-2.070,-1.419)--(-1.975,-1.430)--(-1.869,-1.430)--(-1.760,-1.417)--(-1.470,1.493)--cycle;
\filldraw[fill=black!6] (-1.760,-1.417)--(-1.632,-1.430)--(-1.505,-1.430)--(-1.392,-1.419)--(-1.210,1.454)--cycle;
\filldraw[fill=black!34] (-2.457,-1.419)--(-2.385,-1.413)--(-2.436,-1.396)--cycle;
\filldraw[fill=black!37] (-2.205,-1.430)--(-1.975,-1.430)--(-2.070,-1.419)--(-2.123,-1.416)--cycle;
\filldraw[fill=black!31] (-1.869,-1.430)--(-1.632,-1.430)--(-1.760,-1.417)--cycle;
\filldraw[fill=black!38] (-2.475,-1.430)--(-2.273,-1.430)--(-2.337,-1.418)--(-2.385,-1.413)--(-2.457,-1.419)--cycle;
\filldraw[fill=black!10] (-1.966,1.582)--(-1.706,1.493)--(-1.470,1.493)--(0.179,2.401)--(-0.047,2.461)--(-1.751,1.849)--cycle;
\filldraw[fill=black!36] (-1.505,-1.430)--(-1.100,-1.430)--(-1.247,-1.418)--(-1.392,-1.419)--cycle;
\filldraw[fill=black!7] (-0.338,1.391)--(-0.203,-1.430)--(-0.100,-1.430)--(-0.165,1.386)--cycle;
\filldraw[fill=black!9] (-0.165,1.386)--(0.190,-1.430)--(0.027,1.364)--cycle;
\filldraw[fill=black!9] (0.027,1.364)--(0.190,-1.430)--(0.470,-1.430)--cycle;
\filldraw[fill=black!10] (0.027,1.364)--(0.470,-1.430)--(0.203,1.357)--cycle;
\filldraw[fill=black!24] (0.982,1.450)--(1.728,0.996)--(1.231,1.350)--cycle;
\filldraw[fill=black!17] (0.695,1.312)--(1.340,-1.430)--(1.748,-1.430)--cycle;
\filldraw[fill=black!18] (0.695,1.312)--(1.748,-1.430)--(0.895,1.057)--cycle;
\filldraw[fill=black!23] (0.777,1.356)--(2.319,0.567)--(1.728,0.996)--cycle;
\filldraw[fill=black!15] (0.539,1.329)--(1.032,-1.430)--(1.340,-1.430)--cycle;
\filldraw[fill=black!20] (0.748,1.852)--(0.777,1.356)--(0.925,1.399)--(0.982,1.450)--(0.906,1.662)--cycle;
\filldraw[fill=black!14] (0.376,1.335)--(1.032,-1.430)--(0.539,1.329)--cycle;
\filldraw[fill=black!28] (0.748,1.852)--(2.319,0.567)--(1.382,1.359)--cycle;
\filldraw[fill=black!26] (0.748,1.852)--(0.906,1.662)--(1.728,0.996)--cycle;
\filldraw[fill=black!29] (0.179,2.401)--(0.748,1.852)--(1.382,1.359)--cycle;
\filldraw[fill=black!13] (0.179,2.401)--(0.203,1.357)--(0.376,1.335)--(0.539,1.329)--cycle;
\filldraw[fill=black!27] (0.748,1.852)--(1.728,0.996)--(2.319,0.567)--cycle;
\filldraw[fill=black!25] (0.906,1.662)--(1.231,1.350)--(1.728,0.996)--cycle;
\filldraw[fill=black!21] (0.895,1.057)--(1.061,0.837)--(4.320,-1.430)--cycle;
\filldraw[fill=black!20] (0.895,1.057)--(1.748,-1.430)--(1.061,0.837)--cycle;
\filldraw[fill=black!31] (0.179,2.401)--(1.382,1.359)--(2.319,0.567)--cycle;
\filldraw[fill=black!21] (1.061,0.837)--(1.748,-1.430)--(4.320,-1.430)--cycle;
\filldraw[fill=black!32] (0.179,2.401)--(2.319,0.567)--(1.033,1.673)--cycle;
\filldraw[fill=black!24] (0.906,1.662)--(0.982,1.450)--(1.231,1.350)--cycle;
\filldraw[fill=black!22] (0.695,1.312)--(4.320,-1.430)--(3.947,-0.838)--cycle;
\filldraw[fill=black!15] (0.179,2.401)--(0.539,1.329)--(0.695,1.312)--(0.777,1.356)--cycle;
\filldraw[fill=black!23] (0.925,1.399)--(1.728,0.996)--(0.982,1.450)--cycle;
\filldraw[fill=black!22] (0.695,1.312)--(0.895,1.057)--(4.320,-1.430)--cycle;
\filldraw[fill=black!16] (0.539,1.329)--(1.340,-1.430)--(0.695,1.312)--cycle;
\filldraw[fill=black!11] (-0.165,1.386)--(0.027,1.364)--(0.203,1.357)--(0.179,2.401)--cycle;
\filldraw[fill=black!13] (0.376,1.335)--(0.748,-1.430)--(1.032,-1.430)--cycle;
\filldraw[fill=black!23] (0.777,1.356)--(3.947,-0.838)--(2.319,0.567)--cycle;
\filldraw[fill=black!23] (0.777,1.356)--(1.728,0.996)--(0.925,1.399)--cycle;
\filldraw[fill=black!22] (0.695,1.312)--(3.947,-0.838)--(0.777,1.356)--cycle;
\filldraw[fill=black!17] (0.179,2.401)--(0.777,1.356)--(0.748,1.852)--cycle;
\filldraw[fill=black!12] (0.203,1.357)--(0.748,-1.430)--(0.376,1.335)--cycle;
\filldraw[fill=black!11] (0.203,1.357)--(0.470,-1.430)--(0.748,-1.430)--cycle;
\draw[densely dashed,line width=0.2mm] (0.000,0.000)--(0.000,-1.430);
\draw[line width=0.25mm] (-2.685,-1.430)--(4.470,-1.430);
\fill (0.000,0.000) circle (0.55mm) node[above right=1.6pt,fill=white,rounded corners=1pt,inner sep=1pt,font=\small] {$G$};
\draw[line width=0.25mm,fill=white] (4.320,-1.430) circle (0.6mm) node[above right,inner sep=3pt,font=\small] {$q$};
\node[font=\small] at (0.892,-1.850) {(a) from the front};
\end{scope}
\begin{scope}[shift={(12.570,1.430)}]
\filldraw[fill=black!19] (2.014,0.892)--(0.862,0.710)--(0.953,0.476)--cycle;
\filldraw[fill=black!27] (2.310,0.211)--(2.205,0.438)--(1.280,-0.272)--(1.376,-0.482)--cycle;
\filldraw[fill=black!16] (1.769,1.646)--(0.286,2.093)--(0.397,1.853)--cycle;
\filldraw[fill=black!18] (2.014,0.892)--(1.912,1.168)--(0.763,0.937)--(0.862,0.710)--cycle;
\filldraw[fill=black!20] (1.751,1.849)--(0.047,2.461)--(0.070,2.410)--(0.183,2.284)--cycle;
\filldraw[fill=black!38] (2.527,-1.371)--(2.514,-1.331)--(2.497,-1.321)--(2.148,-1.392)--(2.050,-1.430)--(2.500,-1.430)--(2.518,-1.398)--cycle;
\filldraw[fill=black!38] (2.474,-1.072)--(2.367,-1.263)--(2.442,-1.251)--cycle;
\filldraw[fill=black!38] (2.479,-1.272)--(2.474,-1.072)--(2.442,-1.251)--cycle;
\filldraw[fill=black!22] (2.107,0.663)--(1.034,0.289)--(1.116,0.102)--cycle;
\filldraw[fill=black!38] (2.516,-0.722)--(2.495,-0.531)--(1.769,-1.259)--(1.815,-1.344)--(1.948,-1.430)--(2.050,-1.430)--(2.148,-1.392)--(2.270,-1.308)--(2.492,-0.888)--cycle;
\filldraw[fill=black!21] (2.107,0.663)--(2.014,0.892)--(0.953,0.476)--(1.034,0.289)--cycle;
\filldraw[fill=black!24] (2.205,0.438)--(2.107,0.663)--(1.116,0.102)--(1.197,-0.084)--cycle;
\filldraw[fill=black!15] (1.818,1.465)--(1.769,1.646)--(0.397,1.853)--(0.428,1.758)--(0.532,1.536)--cycle;
\filldraw[fill=black!26] (2.205,0.438)--(1.197,-0.084)--(1.280,-0.272)--cycle;
\filldraw[fill=black!38] (2.492,-0.888)--(2.270,-1.308)--(2.367,-1.263)--(2.474,-1.072)--cycle;
\filldraw[fill=black!17] (1.912,1.168)--(0.610,1.288)--(0.648,1.162)--(0.763,0.937)--cycle;
\filldraw[fill=black!38] (2.497,-1.321)--(2.479,-1.272)--(2.442,-1.251)--(2.367,-1.263)--(2.270,-1.308)--(2.148,-1.392)--cycle;
\filldraw[fill=black!38] (2.535,-1.325)--(2.516,-0.722)--(2.492,-0.888)--(2.474,-1.072)--(2.479,-1.272)--(2.497,-1.321)--(2.514,-1.331)--cycle;
\filldraw[fill=black!38] (2.420,-0.007)--(1.966,1.582)--(1.751,1.849)--(1.769,1.646)--(1.818,1.465)--(1.912,1.168)--(2.014,0.892)--(2.107,0.663)--(2.205,0.438)--(2.310,0.211)--cycle;
\filldraw[fill=black!38] (2.535,-1.325)--(2.514,-1.331)--(2.527,-1.371)--cycle;
\filldraw[fill=black!37] (2.495,-0.531)--(2.474,-0.367)--(1.649,-1.049)--(1.686,-1.140)--(1.769,-1.259)--cycle;
\filldraw[fill=black!34] (2.474,-0.367)--(2.448,-0.187)--(1.539,-0.824)--(1.567,-0.897)--(1.649,-1.049)--cycle;
\filldraw[fill=black!31] (2.448,-0.187)--(2.420,-0.007)--(2.310,0.211)--(1.458,-0.663)--(1.539,-0.824)--cycle;
\filldraw[fill=black!30] (2.310,0.211)--(1.376,-0.482)--(1.458,-0.663)--cycle;
\filldraw[fill=black!38] (1.948,-1.430)--(1.815,-1.344)--(1.853,-1.430)--cycle;
\filldraw[fill=black!16] (1.912,1.168)--(1.818,1.465)--(0.532,1.536)--(0.610,1.288)--cycle;
\filldraw[fill=black!17] (1.769,1.646)--(1.751,1.849)--(0.183,2.284)--(0.286,2.093)--cycle;
\filldraw[fill=black!36] (1.853,-1.430)--(1.815,-1.344)--(1.769,-1.259)--(1.686,-1.140)--(-4.320,-1.430)--cycle;
\filldraw[fill=black!30] (1.686,-1.140)--(1.649,-1.049)--(1.567,-0.897)--(-4.320,-1.430)--cycle;
\filldraw[fill=black!11] (0.047,2.461)--(-0.179,2.401)--(-1.447,1.281)--cycle;
\filldraw[fill=black!10] (0.047,2.461)--(-1.447,1.281)--(-2.250,0.601)--cycle;
\filldraw[fill=black!12] (-0.179,2.401)--(-2.250,0.601)--(-1.447,1.281)--cycle;
\filldraw[fill=black!5] (0.286,2.093)--(0.183,2.284)--(-1.555,0.899)--cycle;
\filldraw[fill=black!8] (0.763,0.937)--(0.648,1.162)--(-2.003,-0.406)--cycle;
\filldraw[fill=black!5] (0.397,1.853)--(-1.524,0.756)--(-3.947,-0.838)--cycle;
\filldraw[fill=black!8] (0.070,2.410)--(-3.947,-0.838)--(-1.580,1.021)--cycle;
\filldraw[fill=black!5] (0.428,1.758)--(0.397,1.853)--(-3.947,-0.838)--cycle;
\filldraw[fill=black!10] (0.953,0.476)--(0.862,0.710)--(-2.003,-0.406)--cycle;
\filldraw[fill=black!9] (0.862,0.710)--(0.763,0.937)--(-2.003,-0.406)--cycle;
\filldraw[fill=black!5] (0.428,1.758)--(-3.947,-0.838)--(-1.789,0.312)--cycle;
\filldraw[fill=black!5] (0.532,1.536)--(0.428,1.758)--(-1.789,0.312)--cycle;
\filldraw[fill=black!15] (-1.033,1.673)--(-2.319,0.567)--(-3.947,-0.838)--cycle;
\filldraw[fill=black!5] (0.610,1.288)--(0.532,1.536)--(-1.789,0.312)--cycle;
\filldraw[fill=black!13] (-0.179,2.401)--(-3.947,-0.838)--(-2.250,0.601)--cycle;
\filldraw[fill=black!13] (1.034,0.289)--(0.953,0.476)--(-4.320,-1.430)--cycle;
\filldraw[fill=black!18] (1.280,-0.272)--(1.197,-0.084)--(-4.320,-1.430)--cycle;
\filldraw[fill=black!16] (1.197,-0.084)--(1.116,0.102)--(-4.320,-1.430)--cycle;
\filldraw[fill=black!11] (0.953,0.476)--(-2.003,-0.406)--(-4.320,-1.430)--cycle;
\filldraw[fill=black!14] (1.116,0.102)--(1.034,0.289)--(-4.320,-1.430)--cycle;
\filldraw[fill=black!7] (0.648,1.162)--(-4.320,-1.430)--(-2.003,-0.406)--cycle;
\filldraw[fill=black!7] (0.648,1.162)--(-3.947,-0.838)--(-4.320,-1.430)--cycle;
\filldraw[fill=black!14] (-0.179,2.401)--(-1.033,1.673)--(-3.947,-0.838)--cycle;
\filldraw[fill=black!5] (0.397,1.853)--(0.286,2.093)--(-1.524,0.756)--cycle;
\filldraw[fill=black!5] (0.286,2.093)--(-3.947,-0.838)--(-1.524,0.756)--cycle;
\filldraw[fill=black!27] (1.567,-0.897)--(1.539,-0.824)--(1.458,-0.663)--(-4.320,-1.430)--cycle;
\filldraw[fill=black!5] (0.286,2.093)--(-1.555,0.899)--(-3.947,-0.838)--cycle;
\filldraw[fill=black!23] (1.458,-0.663)--(1.376,-0.482)--(-4.320,-1.430)--cycle;
\filldraw[fill=black!9] (0.070,2.410)--(0.047,2.461)--(-2.250,0.601)--cycle;
\filldraw[fill=black!8] (0.070,2.410)--(-2.250,0.601)--(-3.947,-0.838)--cycle;
\filldraw[fill=black!6] (0.648,1.162)--(0.610,1.288)--(-3.947,-0.838)--cycle;
\filldraw[fill=black!6] (0.610,1.288)--(-1.789,0.312)--(-3.947,-0.838)--cycle;
\filldraw[fill=black!6] (0.183,2.284)--(-3.947,-0.838)--(-1.555,0.899)--cycle;
\filldraw[fill=black!6] (0.183,2.284)--(-1.580,1.021)--(-3.947,-0.838)--cycle;
\filldraw[fill=black!7] (0.183,2.284)--(0.070,2.410)--(-1.580,1.021)--cycle;
\filldraw[fill=black!21] (1.376,-0.482)--(1.280,-0.272)--(-4.320,-1.430)--cycle;
\draw[densely dashed,line width=0.2mm] (0.000,0.000)--(0.000,-1.430);
\draw[line width=0.25mm] (-4.470,-1.430)--(2.685,-1.430);
\fill (0.000,0.000) circle (0.55mm) node[above right=1.6pt,fill=white,rounded corners=1pt,inner sep=1pt,font=\small] {$G$};
\draw[line width=0.25mm,fill=white] (-4.320,-1.430) circle (0.6mm) node[above left,inner sep=3pt,font=\small] {$q$};
\node[font=\small] at (-0.892,-1.850) {(b) from the back};
\end{scope}
\begin{scope}[shift={(2.535,-3.917)}]
\filldraw[fill=black!38] (-0.778,-1.519)--(-0.602,-2.545)--(-0.554,-1.589)--cycle;
\filldraw[fill=black!8] (-2.014,1.663)--(-0.862,2.493)--(-0.953,2.529)--cycle;
\filldraw[fill=black!35] (-1.760,-1.871)--(-1.210,-1.254)--(-1.470,-0.991)--cycle;
\filldraw[fill=black!26] (-2.436,-0.718)--(-2.385,-0.859)--(-2.337,-0.981)--(-1.706,-0.650)--(-1.966,0.064)--cycle;
\filldraw[fill=black!14] (-2.310,1.558)--(-2.205,1.639)--(-1.280,2.447)--(-1.376,2.373)--cycle;
\filldraw[fill=black!25] (-0.554,-1.589)--(-0.338,-1.645)--(-0.165,-1.660)--(0.179,0.090)--cycle;
\filldraw[fill=black!4] (-1.769,1.218)--(-0.286,1.565)--(-0.397,1.866)--cycle;
\filldraw[fill=black!38] (-0.602,-2.545)--(-0.409,-2.582)--(-0.203,-2.614)--(-0.338,-1.645)--cycle;
\filldraw[fill=black!38] (-1.247,-2.269)--(-0.778,-1.519)--(-0.998,-1.392)--cycle;
\filldraw[fill=black!7] (-2.014,1.663)--(-1.912,1.582)--(-0.763,2.438)--(-0.862,2.493)--cycle;
\filldraw[fill=black!7] (-1.751,0.772)--(-0.047,0.645)--(-0.070,0.837)--(-0.183,1.226)--cycle;
\filldraw[fill=black!19] (-1.470,-0.991)--(-1.210,-1.254)--(-0.998,-1.392)--(0.179,0.090)--cycle;
\filldraw[fill=black!23] (-0.998,-1.392)--(-0.778,-1.519)--(-0.554,-1.589)--(0.179,0.090)--cycle;
\filldraw[fill=black!10] (-2.107,1.673)--(-1.034,2.534)--(-1.116,2.522)--cycle;
\filldraw[fill=black!38] (-0.966,-2.405)--(-0.785,-2.478)--(-0.602,-2.545)--(-0.778,-1.519)--cycle;
\filldraw[fill=black!9] (-2.107,1.673)--(-2.014,1.663)--(-0.953,2.529)--(-1.034,2.534)--cycle;
\filldraw[fill=black!22] (-2.535,0.266)--(-2.527,0.117)--(-2.518,-0.005)--(-2.492,-0.284)--(-2.475,-0.428)--(-2.457,-0.574)--(-2.436,-0.718)--(-1.966,0.064)--(-2.420,1.425)--(-2.448,1.376)--(-2.474,1.306)--(-2.495,1.220)--(-2.516,1.093)--cycle;
\filldraw[fill=black!12] (-2.205,1.639)--(-2.107,1.673)--(-1.116,2.522)--(-1.197,2.493)--cycle;
\filldraw[fill=black!4] (-1.818,1.392)--(-1.769,1.218)--(-0.397,1.866)--(-0.428,1.955)--(-0.532,2.139)--cycle;
\filldraw[fill=black!13] (-2.205,1.639)--(-1.197,2.493)--(-1.280,2.447)--cycle;
\filldraw[fill=black!38] (-0.165,-1.660)--(-0.100,-2.622)--(0.190,-2.633)--cycle;
\filldraw[fill=black!6] (-1.912,1.582)--(-0.610,2.298)--(-0.648,2.358)--(-0.763,2.438)--cycle;
\filldraw[fill=black!38] (-1.392,-2.176)--(-1.247,-2.269)--(-0.998,-1.392)--(-1.210,-1.254)--cycle;
\filldraw[fill=black!38] (-0.602,-2.545)--(-0.338,-1.645)--(-0.554,-1.589)--cycle;
\filldraw[fill=black!38] (-1.247,-2.269)--(-1.100,-2.342)--(-0.966,-2.405)--(-0.778,-1.519)--cycle;
\filldraw[fill=black!28] (-2.337,-0.981)--(-2.273,-1.119)--(-2.205,-1.257)--(-2.123,-1.415)--(-1.706,-0.650)--cycle;
\filldraw[fill=black!14] (-2.420,1.425)--(-1.966,0.064)--(-1.751,0.772)--(-1.769,1.218)--(-1.818,1.392)--(-1.912,1.582)--(-2.014,1.663)--(-2.107,1.673)--(-2.205,1.639)--(-2.310,1.558)--cycle;
\filldraw[fill=black!31] (-2.123,-1.415)--(-2.070,-1.492)--(-1.470,-0.991)--(-1.706,-0.650)--cycle;
\filldraw[fill=black!33] (-2.070,-1.492)--(-1.975,-1.614)--(-1.869,-1.743)--(-1.760,-1.871)--(-1.470,-0.991)--cycle;
\filldraw[fill=black!37] (-1.760,-1.871)--(-1.632,-1.982)--(-1.505,-2.087)--(-1.392,-2.176)--(-1.210,-1.254)--cycle;
\filldraw[fill=black!5] (-1.912,1.582)--(-1.818,1.392)--(-0.532,2.139)--(-0.610,2.298)--cycle;
\filldraw[fill=black!15] (-1.966,0.064)--(-1.706,-0.650)--(-1.470,-0.991)--(0.179,0.090)--(-0.047,0.645)--(-1.751,0.772)--cycle;
\filldraw[fill=black!5] (-1.769,1.218)--(-1.751,0.772)--(-0.183,1.226)--(-0.286,1.565)--cycle;
\filldraw[fill=black!38] (-0.338,-1.645)--(-0.203,-2.614)--(-0.100,-2.622)--(-0.165,-1.660)--cycle;
\filldraw[fill=black!38] (-0.165,-1.660)--(0.190,-2.633)--(0.027,-1.661)--cycle;
\filldraw[fill=black!38] (0.027,-1.661)--(0.190,-2.633)--(0.470,-2.613)--cycle;
\filldraw[fill=black!38] (0.027,-1.661)--(0.470,-2.613)--(0.203,-1.638)--cycle;
\filldraw[fill=black!36] (0.982,-0.924)--(1.728,-0.576)--(1.231,-0.713)--cycle;
\filldraw[fill=black!38] (0.695,-1.474)--(1.340,-2.352)--(1.748,-2.120)--cycle;
\filldraw[fill=black!38] (0.695,-1.474)--(1.748,-2.120)--(0.895,-1.468)--cycle;
\filldraw[fill=black!38] (0.777,-1.345)--(2.319,-0.347)--(1.728,-0.576)--cycle;
\filldraw[fill=black!25] (-0.047,0.645)--(0.179,0.090)--(1.447,0.292)--cycle;
\filldraw[fill=black!24] (-0.047,0.645)--(1.447,0.292)--(2.250,0.255)--cycle;
\filldraw[fill=black!26] (0.179,0.090)--(2.250,0.255)--(1.447,0.292)--cycle;
\filldraw[fill=black!21] (-0.286,1.565)--(-0.183,1.226)--(1.555,0.841)--cycle;
\filldraw[fill=black!38] (0.539,-1.545)--(1.032,-2.480)--(1.340,-2.352)--cycle;
\filldraw[fill=black!33] (0.748,-0.438)--(0.777,-1.345)--(0.925,-1.088)--(0.982,-0.924)--(0.906,-0.611)--cycle;
\filldraw[fill=black!26] (-0.763,2.438)--(-0.648,2.358)--(2.003,1.127)--cycle;
\filldraw[fill=black!21] (-0.397,1.866)--(1.524,1.014)--(3.947,0.094)--cycle;
\filldraw[fill=black!38] (0.376,-1.603)--(1.032,-2.480)--(0.539,-1.545)--cycle;
\filldraw[fill=black!23] (-0.070,0.837)--(3.947,0.094)--(1.580,0.641)--cycle;
\filldraw[fill=black!22] (-0.428,1.955)--(-0.397,1.866)--(3.947,0.094)--cycle;
\filldraw[fill=black!27] (-0.862,2.493)--(-0.763,2.438)--(2.003,1.127)--cycle;
\filldraw[fill=black!22] (-0.428,1.955)--(3.947,0.094)--(1.789,1.087)--cycle;
\filldraw[fill=black!31] (0.748,-0.438)--(2.319,-0.347)--(1.382,-0.288)--cycle;
\filldraw[fill=black!22] (-0.532,2.139)--(-0.428,1.955)--(1.789,1.087)--cycle;
\filldraw[fill=black!28] (1.033,0.001)--(2.319,-0.347)--(3.947,0.094)--cycle;
\filldraw[fill=black!22] (-0.610,2.298)--(-0.532,2.139)--(1.789,1.087)--cycle;
\filldraw[fill=black!26] (0.179,0.090)--(3.947,0.094)--(2.250,0.255)--cycle;
\filldraw[fill=black!33] (0.748,-0.438)--(0.906,-0.611)--(1.728,-0.576)--cycle;
\filldraw[fill=black!25] (-0.648,2.358)--(4.320,0.000)--(2.003,1.127)--cycle;
\filldraw[fill=black!30] (0.179,0.090)--(0.748,-0.438)--(1.382,-0.288)--cycle;
\filldraw[fill=black!29] (0.179,0.090)--(0.203,-1.638)--(0.376,-1.603)--(0.539,-1.545)--cycle;
\filldraw[fill=black!25] (-0.648,2.358)--(3.947,0.094)--(4.320,0.000)--cycle;
\filldraw[fill=black!27] (0.179,0.090)--(1.033,0.001)--(3.947,0.094)--cycle;
\filldraw[fill=black!32] (0.748,-0.438)--(1.728,-0.576)--(2.319,-0.347)--cycle;
\filldraw[fill=black!21] (-0.397,1.866)--(-0.286,1.565)--(1.524,1.014)--cycle;
\filldraw[fill=black!21] (-0.286,1.565)--(3.947,0.094)--(1.524,1.014)--cycle;
\filldraw[fill=black!21] (-0.286,1.565)--(1.555,0.841)--(3.947,0.094)--cycle;
\filldraw[fill=black!34] (0.906,-0.611)--(1.231,-0.713)--(1.728,-0.576)--cycle;
\filldraw[fill=black!38] (0.895,-1.468)--(1.061,-1.460)--(4.320,0.000)--cycle;
\filldraw[fill=black!38] (0.895,-1.468)--(1.748,-2.120)--(1.061,-1.460)--cycle;
\filldraw[fill=black!24] (-0.070,0.837)--(-0.047,0.645)--(2.250,0.255)--cycle;
\filldraw[fill=black!29] (0.179,0.090)--(1.382,-0.288)--(2.319,-0.347)--cycle;
\filldraw[fill=black!38] (1.061,-1.460)--(1.748,-2.120)--(4.320,0.000)--cycle;
\filldraw[fill=black!28] (0.179,0.090)--(2.319,-0.347)--(1.033,0.001)--cycle;
\filldraw[fill=black!34] (0.906,-0.611)--(0.982,-0.924)--(1.231,-0.713)--cycle;
\filldraw[fill=black!38] (0.695,-1.474)--(4.320,0.000)--(3.947,0.094)--cycle;
\filldraw[fill=black!30] (0.179,0.090)--(0.539,-1.545)--(0.695,-1.474)--(0.777,-1.345)--cycle;
\filldraw[fill=black!37] (0.925,-1.088)--(1.728,-0.576)--(0.982,-0.924)--cycle;
\filldraw[fill=black!38] (0.695,-1.474)--(0.895,-1.468)--(4.320,0.000)--cycle;
\filldraw[fill=black!38] (0.539,-1.545)--(1.340,-2.352)--(0.695,-1.474)--cycle;
\filldraw[fill=black!23] (-0.070,0.837)--(2.250,0.255)--(3.947,0.094)--cycle;
\filldraw[fill=black!28] (-0.165,-1.660)--(0.027,-1.661)--(0.203,-1.638)--(0.179,0.090)--cycle;
\filldraw[fill=black!38] (0.376,-1.603)--(0.748,-2.563)--(1.032,-2.480)--cycle;
\filldraw[fill=black!24] (-0.648,2.358)--(-0.610,2.298)--(3.947,0.094)--cycle;
\filldraw[fill=black!23] (-0.610,2.298)--(1.789,1.087)--(3.947,0.094)--cycle;
\filldraw[fill=black!22] (-0.183,1.226)--(3.947,0.094)--(1.555,0.841)--cycle;
\filldraw[fill=black!22] (-0.183,1.226)--(1.580,0.641)--(3.947,0.094)--cycle;
\filldraw[fill=black!22] (-0.183,1.226)--(-0.070,0.837)--(1.580,0.641)--cycle;
\filldraw[fill=black!38] (0.777,-1.345)--(3.947,0.094)--(2.319,-0.347)--cycle;
\filldraw[fill=black!38] (0.777,-1.345)--(1.728,-0.576)--(0.925,-1.088)--cycle;
\filldraw[fill=black!38] (0.695,-1.474)--(3.947,0.094)--(0.777,-1.345)--cycle;
\filldraw[fill=black!31] (0.179,0.090)--(0.777,-1.345)--(0.748,-0.438)--cycle;
\filldraw[fill=black!38] (0.203,-1.638)--(0.748,-2.563)--(0.376,-1.603)--cycle;
\filldraw[fill=black!38] (0.203,-1.638)--(0.470,-2.613)--(0.748,-2.563)--cycle;
\fill (0.000,0.000) circle (0.55mm) node[above right=1.6pt,fill=white,rounded corners=1pt,inner sep=1pt,font=\small] {$G$};
\draw[line width=0.25mm,fill=white] (4.320,0.000) circle (0.6mm) node[right,inner sep=3pt,font=\small] {$q$};
\node[font=\small] at (0.892,-3.053) {(c) from above};
\end{scope}
\begin{scope}[shift={(11.334,-5.120)}]
\filldraw[fill=black!38] (1.519,1.421)--(2.545,-1.413)--(1.589,1.419)--cycle;
\filldraw[fill=black!8] (-1.663,0.892)--(-2.493,0.710)--(-2.529,0.476)--cycle;
\filldraw[fill=black!26] (1.871,-1.417)--(1.254,1.454)--(0.991,1.493)--cycle;
\filldraw[fill=black!16] (0.718,-1.396)--(0.859,-1.413)--(0.981,-1.418)--(0.650,1.493)--(-0.064,1.582)--cycle;
\filldraw[fill=black!11] (-1.558,0.211)--(-1.639,0.438)--(-2.447,-0.272)--(-2.373,-0.482)--cycle;
\filldraw[fill=black!28] (1.589,1.419)--(1.645,1.391)--(1.660,1.386)--(-0.090,2.401)--cycle;
\filldraw[fill=black!8] (-1.218,1.646)--(-1.565,2.093)--(-1.866,1.853)--cycle;
\filldraw[fill=black!38] (2.545,-1.413)--(2.582,-1.430)--(2.614,-1.430)--(1.645,1.391)--cycle;
\filldraw[fill=black!33] (2.269,-1.418)--(1.519,1.421)--(1.392,1.455)--cycle;
\filldraw[fill=black!8] (-1.663,0.892)--(-1.582,1.168)--(-2.438,0.937)--(-2.493,0.710)--cycle;
\filldraw[fill=black!10] (-0.772,1.849)--(-0.645,2.461)--(-0.837,2.410)--(-1.226,2.284)--cycle;
\filldraw[fill=black!20] (0.991,1.493)--(1.254,1.454)--(1.392,1.455)--(-0.090,2.401)--cycle;
\filldraw[fill=black!25] (1.392,1.455)--(1.519,1.421)--(1.589,1.419)--(-0.090,2.401)--cycle;
\filldraw[fill=black!38] (-0.117,-1.371)--(-0.382,-1.331)--(-0.497,-1.321)--(-1.232,-1.392)--(-1.342,-1.430)--(0.126,-1.430)--(0.005,-1.398)--cycle;
\filldraw[fill=black!19] (-0.924,-1.072)--(-0.972,-1.263)--(-0.803,-1.251)--cycle;
\filldraw[fill=black!18] (-0.657,-1.272)--(-0.924,-1.072)--(-0.803,-1.251)--cycle;
\filldraw[fill=black!9] (-1.673,0.663)--(-2.534,0.289)--(-2.522,0.102)--cycle;
\filldraw[fill=black!36] (2.405,-1.430)--(2.478,-1.430)--(2.545,-1.413)--(1.519,1.421)--cycle;
\filldraw[fill=black!17] (-1.093,-0.722)--(-1.220,-0.531)--(-1.801,-1.259)--(-1.696,-1.344)--(-1.477,-1.430)--(-1.342,-1.430)--(-1.232,-1.392)--(-1.115,-1.308)--(-1.040,-0.888)--cycle;
\filldraw[fill=black!9] (-1.673,0.663)--(-1.663,0.892)--(-2.529,0.476)--(-2.534,0.289)--cycle;
\filldraw[fill=black!12] (-0.266,-1.325)--(-0.117,-1.371)--(0.005,-1.398)--(0.284,-1.430)--(0.428,-1.430)--(0.574,-1.419)--(0.718,-1.396)--(-0.064,1.582)--(-1.425,-0.007)--(-1.376,-0.187)--(-1.306,-0.367)--(-1.220,-0.531)--(-1.093,-0.722)--cycle;
\filldraw[fill=black!10] (-1.639,0.438)--(-1.673,0.663)--(-2.522,0.102)--(-2.493,-0.084)--cycle;
\filldraw[fill=black!7] (-1.392,1.465)--(-1.218,1.646)--(-1.866,1.853)--(-1.955,1.758)--(-2.139,1.536)--cycle;
\filldraw[fill=black!38] (2.478,-1.430)--(2.582,-1.430)--(2.545,-1.413)--cycle;
\filldraw[fill=black!10] (-1.639,0.438)--(-2.493,-0.084)--(-2.447,-0.272)--cycle;
\filldraw[fill=black!38] (1.660,1.386)--(2.622,-1.430)--(2.633,-1.430)--cycle;
\filldraw[fill=black!18] (-1.040,-0.888)--(-1.115,-1.308)--(-0.972,-1.263)--(-0.924,-1.072)--cycle;
\filldraw[fill=black!7] (-1.582,1.168)--(-2.298,1.288)--(-2.358,1.162)--(-2.438,0.937)--cycle;
\filldraw[fill=black!29] (-0.497,-1.321)--(-0.657,-1.272)--(-0.803,-1.251)--(-0.972,-1.263)--(-1.115,-1.308)--(-1.232,-1.392)--cycle;
\filldraw[fill=black!15] (-0.266,-1.325)--(-1.093,-0.722)--(-1.040,-0.888)--(-0.924,-1.072)--(-0.657,-1.272)--(-0.497,-1.321)--(-0.382,-1.331)--cycle;
\filldraw[fill=black!22] (0.005,-1.398)--(0.126,-1.430)--(0.284,-1.430)--cycle;
\filldraw[fill=black!31] (2.176,-1.419)--(2.269,-1.418)--(1.392,1.455)--(1.254,1.454)--cycle;
\filldraw[fill=black!38] (2.545,-1.413)--(1.645,1.391)--(1.589,1.419)--cycle;
\filldraw[fill=black!34] (2.269,-1.418)--(2.342,-1.430)--(2.405,-1.430)--(1.519,1.421)--cycle;
\filldraw[fill=black!18] (0.981,-1.418)--(1.119,-1.430)--(1.257,-1.430)--(1.415,-1.416)--(0.650,1.493)--cycle;
\filldraw[fill=black!6] (-1.425,-0.007)--(-0.064,1.582)--(-0.772,1.849)--(-1.218,1.646)--(-1.392,1.465)--(-1.582,1.168)--(-1.663,0.892)--(-1.673,0.663)--(-1.639,0.438)--(-1.558,0.211)--cycle;
\filldraw[fill=black!21] (1.415,-1.416)--(1.492,-1.419)--(0.991,1.493)--(0.650,1.493)--cycle;
\filldraw[fill=black!23] (1.492,-1.419)--(1.614,-1.430)--(1.743,-1.430)--(1.871,-1.417)--(0.991,1.493)--cycle;
\filldraw[fill=black!28] (1.871,-1.417)--(1.982,-1.430)--(2.087,-1.430)--(2.176,-1.419)--(1.254,1.454)--cycle;
\filldraw[fill=black!26] (-0.266,-1.325)--(-0.382,-1.331)--(-0.117,-1.371)--cycle;
\filldraw[fill=black!15] (-1.220,-0.531)--(-1.306,-0.367)--(-2.020,-1.049)--(-1.943,-1.140)--(-1.801,-1.259)--cycle;
\filldraw[fill=black!33] (0.574,-1.419)--(0.859,-1.413)--(0.718,-1.396)--cycle;
\filldraw[fill=black!14] (-1.306,-0.367)--(-1.376,-0.187)--(-2.191,-0.824)--(-2.144,-0.897)--(-2.020,-1.049)--cycle;
\filldraw[fill=black!12] (-1.376,-0.187)--(-1.425,-0.007)--(-1.558,0.211)--(-2.289,-0.663)--(-2.191,-0.824)--cycle;
\filldraw[fill=black!12] (-1.558,0.211)--(-2.373,-0.482)--(-2.289,-0.663)--cycle;
\filldraw[fill=black!21] (-1.477,-1.430)--(-1.696,-1.344)--(-1.588,-1.430)--cycle;
\filldraw[fill=black!38] (1.257,-1.430)--(1.614,-1.430)--(1.492,-1.419)--(1.415,-1.416)--cycle;
\filldraw[fill=black!38] (1.743,-1.430)--(1.982,-1.430)--(1.871,-1.417)--cycle;
\filldraw[fill=black!38] (0.428,-1.430)--(1.119,-1.430)--(0.981,-1.418)--(0.859,-1.413)--(0.574,-1.419)--cycle;
\filldraw[fill=black!7] (-1.582,1.168)--(-1.392,1.465)--(-2.139,1.536)--(-2.298,1.288)--cycle;
\filldraw[fill=black!16] (-0.064,1.582)--(0.650,1.493)--(0.991,1.493)--(-0.090,2.401)--(-0.645,2.461)--(-0.772,1.849)--cycle;
\filldraw[fill=black!8] (-1.218,1.646)--(-0.772,1.849)--(-1.226,2.284)--(-1.565,2.093)--cycle;
\filldraw[fill=black!38] (2.087,-1.430)--(2.342,-1.430)--(2.269,-1.418)--(2.176,-1.419)--cycle;
\filldraw[fill=black!38] (1.645,1.391)--(2.614,-1.430)--(2.622,-1.430)--(1.660,1.386)--cycle;
\fill (0.000,0.000) circle (0.55mm) node[above right=1.6pt,fill=white,rounded corners=1pt,inner sep=1pt,font=\small] {$G$};
\node[font=\small] at (0.050,-1.850) {(d) from the left end};
\end{scope}
\end{tikzpicture}
\caption{Four views of the polyhedron in its stable position. The horizontal line in (a) and (b) is the plane on which it rests, the dashed line is the perpendicular from the centre of mass $G$, and $q$ is the unstable equilibrium.}
\label{fig:views}
\end{figure}

Some of the inequalities that exclude further equilibria hold only by a small margin. If they are written as inequalities for cosines of angles, the smallest margin is about $5\cdot10^{-6}$ (computed in floating point). Small errors in the manufacture of a physical copy can therefore create further equilibria.

\section{Verification}\label{sec:ver}

\subsection{Exact arithmetic}

Two programs in the archive check the polyhedron. They need only the standard library of Python, and every decision is the sign of an integer or of a fraction.

The program \texttt{check\_245.py} contains the coordinates. It finds the faces, checks that every face plane supports all vertices, that the faces form a closed connected surface and that Euler's formula holds, computes the centre of mass as a sum over tetrahedra, and evaluates the comparisons of Section~\ref{sec:def} for every face, edge and vertex. The program \texttt{recount.py} reads the data file. It was written later by a separate session of the AI system that had not seen the first program. It constructs the convex hull by adding the points one after the other, computes the centre of mass in two ways, and decides the equilibria in two ways, once from the definition and once with the criteria of~\cite[Remark~2]{BP}, which use only neighbouring faces and vertices.

Both programs find $128$ faces, $245$ edges, $119$ vertices, one stable, no saddle-type and one unstable equilibrium, and none of the compared numbers is zero. Each program runs for less than one minute on a personal computer. If the first coordinate of the first vertex is changed by one part in $10^9$, or if this vertex is removed, \texttt{check\_245.py} rejects the data.

\subsection{The proof in Lean}\label{sec:lean}

Theorem~\ref{thm:main} was also proved in the proof assistant Lean~4~\cite{Lean} with the library Mathlib~\cite{mathlib} (version 4.37.1 of both). The statement is in the file \texttt{Challenge.lean}, which has $132$ lines and can be read without the proof. In this file the centre of mass is defined by the integral above, faces and edges are the exposed subsets of dimension two and one, vertices are the extreme points, and equilibria are defined by~\eqref{eq:eq}. The theorem \texttt{Gomboc.main} says that there is a finite set of points with rational coordinates whose convex hull $P$ has the following properties:
\begin{itemize}
\item $P$ has interior points, and its centre of mass is one of them;
\item $P$ has exactly $128$ faces, $245$ edges and $119$ vertices;
\item every equilibrium of $P$ is nondegenerate, and exactly one is stable, none is of saddle type and exactly one is unstable.
\end{itemize}

The proof has two parts. A general theorem says that these counts are correct for every polyhedron whose integer data pass a finite check. The data consist of the vertices, the faces with their planes and neighbours, the edges, a hint for every decision about an equilibrium, and a small box that contains the centre of mass. The kernel of Lean then evaluates this check for our polyhedron. It comprises $15\,232$ comparisons of a vertex with a face plane, $8\,128$ pairs of faces, $234$ determinants and $863$ sign conditions for the equilibria, with integers of up to $333$ digits. The centre of mass is enclosed in a box with side length $2\cdot10^{-24}$, because the common denominator of its exact coordinates has more than $12\,000$ digits.

The proof uses only the three standard axioms of Lean (\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}). The compiled modules were checked again with the program \texttt{leanchecker}, and the independent proof checker \texttt{nanoda} accepted all $44\,100$ declarations on which the theorems in \texttt{Challenge.lean} depend, including those from Mathlib.

Two further theorems test the definitions. The first says that a cube has $6$ stable, $12$ saddle-type and $8$ unstable equilibria. This would also be true if faces, edges and vertices were counted instead of equilibria. The second concerns a sheared box with $6$ faces, $12$ edges and $8$ vertices and says that it has $4$ stable, $6$ saddle-type and $4$ unstable equilibria.

\subsection{What is not verified}\label{sec:notver}

The proof in Lean does not cover the following points.
\begin{itemize}
\item It does not show that the formal definitions express what this text says. They were compared with~\cite{BP} by a session of the AI system, not by a human expert.
\item It does not show that the points in the Lean project are those of the data file. Two separate programs compared them, and they agree exactly.
\item It does not show that $245$ is minimal or that no smaller example has been published.
\item The problem page of~\cite{LTS} also requires that no perpendicular from the centre of mass to the line of an edge ends at an endpoint of this edge. This is slightly more than nondegeneracy in the sense of Section~\ref{sec:def}. It was checked in exact arithmetic by the two programs, but not in Lean.
\item It says nothing about physical copies.
\end{itemize}

\section{How the polyhedron was found}\label{sec:search}

\paragraph{Starting material.} The polyhedron was not constructed from scratch. A computer search changed and recombined the combinatorial structures of the polyhedra in Table~\ref{tab:start}, which other authors had published in pull requests to~\cite{LTS}. Most of them are related to one another. We did not trace which parts of them survive in the final structure.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
pull request & author & faces & origin according to its author \\ \midrule
\pr{329611}~\cite{PR329611} & Cameron-Lyons & $112$ to $132$ & \pr{286371} and \pr{296967} \\
\pr{247861}~\cite{PR247861} & granaria & $113$ & constructed from scratch \\
\pr{258111}~\cite{PR258111} & mmwth (W.~ter Haar) & $113$ & \pr{247861} \\
\pr{264534}~\cite{PR264534} & granaria & $112$ & \pr{247861} and \pr{258111}; see also~\cite{Jo112} \\
\pr{286371}~\cite{PR286371} & mikkolaaks0 & $112$ & \pr{264534} \\
\pr{332227}~\cite{PR332227} & cornels-lab & $112$ & \pr{286371} \\
\pr{333779}~\cite{PR333779} & qadmium & $111$ & random polyhedra and descendants of \pr{264534} \\
\pr{224987}~\cite{PR224987} & futurum-dev & $116$ & earlier polyhedra of the same author \\
\pr{221417}~\cite{PR221417} & batmanvane & $123$ & the polyhedron with $124$ faces of \pr{222345}~\cite{PR222345} \\
& & & (futurum-dev), with one face removed \\ \bottomrule
\end{tabular}
\caption{The polyhedra from which the search started. Eleven polyhedra were taken from the first pull request and one from each of the others. The pull request \pr{296967}~\cite{PR296967} is by rongou and started from \pr{286371}.}
\label{tab:start}
\end{table}

\paragraph{Method.} For a fixed combinatorial structure the search treats the planes of the faces and the vertices as joint unknowns. For every face except one it prescribes a neighbouring face that is closer to the reference point, and for every vertex except one a neighbouring vertex that is farther away, in such a way that no further equilibria can occur. Under these conditions it minimizes the distance between the centre of mass and the reference point. If the distance becomes zero, the structure gives an example. The structure is changed by contracting edges, by the inverse operation, and by exchanging parts between two structures.

These methods come from earlier work. Contracting edges and exchanging the contracted ones, with planes and vertices as joint unknowns, was used in~\cite{PR296967,PR329611}, and the subdivision of edges on the polar side, which adds faces, in~\cite{PR329611}. The minimization of the distance under prescribed trees of such relations, and the change of structures by annealing and recombination, were used in~\cite{PR333779}. The search also made use of the failed attempts that are documented in~\cite{BV}. It added three things: populations of structures that are improved separately before they are combined; a rebuilding step, which adds many faces and vertices to a good structure and then contracts edges in random order; and the passage to the combinatorial dual, which exchanges faces and vertices and preserves the prescribed relations. We did not search the literature for earlier uses of these three ideas and do not claim that they are new.

\paragraph{Course of the search.} The search ran on a personal computer on 22 and 23 December 2026. It found an example with $258$ edges within one hour, one with $250$ edges after about five hours, and the example of Theorem~\ref{thm:main} after about eighteen hours. In six further hours it did not find an example with $244$ edges. This does not show that there is none.

\section{The archive and its licences}

The archive~\cite{data} contains this paper, the data file, the two programs of Section~\ref{sec:ver}, and the Lean project. The paper is published under the licence CC BY 4.0. The polyhedron, the programs and the Lean project are published under the Apache License 2.0, because the polyhedra from which the search started were contributed to~\cite{LTS} under this licence. The structure and all coordinates were changed. The archive includes the text of the licence and the notices of the original repository.

\section{Use of AI and the role of the author}\label{sec:ai}

\paragraph{What was done by AI.} The polyhedron, the definitions and proofs in Lean, all programs and the text of this paper were produced by the AI system Claude Opus 5.6 (Anthropic), used through Claude Code on 22 and 23 December 2026. The work was divided among several sessions. A session is a separate conversation with the AI system; it knows the work of other sessions only from files and messages. One session found the polyhedron and wrote the program \texttt{check\_245.py}. A second session wrote the definitions and proofs in Lean for an earlier example with $246$ edges, and a third one inserted the data of the final polyhedron and ran all checks. A fourth session, which had not taken part in the earlier work, compared the statement in Lean with the literature, wrote the program \texttt{recount.py}, compiled the Lean project again, added the test with the sheared box, and compared the statements about earlier work with the sources. Coordinating sessions wrote the instructions for the other sessions, including the criteria for success, the rule for stopping the search and the methods to be tried first. They also compared the list of sources with the material that the first session had read, and wrote this text, in part from sentences proposed by the fourth session. The finished text was not checked by a further session.

\paragraph{What was done by the author.} The author initiated the project of attacking open problems with AI, chose this problem from several candidates proposed by the AI system, started the search on a personal computer, adjusted its computing load several times while it ran, and left the decision when to stop to the AI system. The author proposed to check the result with Lean instead of having the computation verified by a separate session, started the third and the fourth session, and decided to publish the result.

\paragraph{Limits.} The author has no mathematical training beyond school level and did not check the mathematics personally. The claim that the theorem is correct rests on the proof in Lean and on the programs, which anyone can run. That the statement in Lean means what Theorem~\ref{thm:main} says was checked only by sessions of the same AI model, so errors that this model tends to overlook could have remained undetected. No human expert has reviewed this work so far. Comments and corrections are welcome. Questions about the mathematics will be answered with the help of an AI system.

An AI system cannot take responsibility for a publication and is therefore not listed as an author.

\end{document}